\documentclass[10pt,a4paper]{article}
\usepackage[left=22mm,right=22mm,top=22mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}

\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{muted}{HTML}{466471}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The second-order finite-sample correction in Robbins' expected-rank problem},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{.7ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.5ex}{.6ex}
\setlist{nosep,leftmargin=1.6em}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{corollary}{Corollary}
\numberwithin{equation}{section}
\title{The second-order finite-sample correction in Robbins' expected-rank problem}
\author{Wentao Meng (contributor)}
\date{15 December 2026}

\newcommand{\calC}{\mathcal C}
\newcommand{\calR}{\mathcal R}

\newcommand{\calU}{\mathcal U}

\newcommand{\lpa}{\log(\mathrm e/a)}
\newcommand{\ks}{\kappa}
\newcommand{\bB}{\mathcal B}

\newcommand{\gap}{\mathcal I}
\newcommand{\sur}{\mathcal A}

\begin{document}
{\noindent\small\color{muted} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT\hfill 15 December 2026\par}
\vspace{0.7em}
{\noindent\LARGE\bfseries The second-order finite-sample correction in Robbins' expected-rank problem\par}
\vspace{0.55em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}
\begin{abstract}
Let $v_n$ be the least expected rank attainable by selecting one of $n$ independent uniform observations without recall, and let $v$ be its limit. We study the next term after the logarithmic finite-sample correction. By comparing an experiment that reveals two observations together with one that reveals them successively, we obtain the expansion $n(v-v_n)=2\kappa\log n+D+o(1)$. We represent the constant $D$ by absolutely convergent integrals and a series. The argument retains a separate contribution from the final few pairs. We do not compute $D$ or the exact value of $v$.
\end{abstract}

\noindent{\small\textbf{Provenance.} This work was primarily generated with OpenAI Codex, which developed the mathematical arguments, prepared the manuscript and worked on the computational checks. A human has checked and understood some parts of the contribution. The results have not been externally refereed.}\par

\section*{The correction beyond the leading term}
A decision to accept an observation is irrevocable, and a selection is compulsory by the last observation. The loss is rank in the full sample, with rank one for the minimum. Write $\tau_n$ for the optimal stopping index, choosing acceptance in a tie. The limiting constant of the late survival probability is
\[
 \kappa=\lim_{a\downarrow0}\lim_{n\to\infty}
 \frac{\Pp(\tau_n>n-\lfloor an\rfloor)}{a^2}
 =\tfrac12\lim_{n\to\infty}n\E X_{\tau_n}.
\]
The convergence and Poisson representation have a substantial literature \cite{bf,gnedin}. The leading logarithmic term and the time-height identity have been reported by sinana \cite{sinana}. Our object is the convergence of $n(v-v_n)-2\kappa\log n$ to a finite constant. This is an asymptotic statement. Extrapolation of estimates at a few sample sizes does not give certified bounds on $v$.

Pair $2n$ consecutive observations. Starting with rank among pair minima, first vary the weight $\lambda$ assigned to every pair maximum that beats the selected value. The increase from zero to one changes the objective to ordinary rank with recall within each pair. Then vary the probability $p$ of being allowed this recall, using independent coins whose outcomes are revealed only at the start of the corresponding pair. The envelope comparisons produce the exact decomposition
\[
 n(v_{2n}-v_n)=\int_0^1L_n(\lambda)\dd\lambda+\int_0^1K_n(p)\dd p.
\]
The first cost counts beating maxima. The second measures the value of the extra decision information. Their expansions have respective logarithmic coefficients $2\kappa/3$ and $\kappa/3$. Keeping the integer terminal layer and matching it to the interior limit gives finite remainders $D_C,D_R$. Dyadic summation yields $D=2D_C+2D_R+2\kappa\log 2$. The resulting combination $4v_{4n}-4v_{2n}+v_n=v+o(n^{-1})$ has no asserted one-sided error control.

Sections~1--3 construct the comparison and estimates for within-pair recall. Sections~4--6 treat limits of the optimal policy and the effect of inserting a pair. Section~7 assembles the absolutely convergent contributions. The ancillary file \texttt{paired\_checks.py} uses standard-library rational arithmetic for finite diagnostics with artificial discrete laws, including ties. Its output does not verify the limiting argument.
\clearpage
\linespread{1.04}\selectfont
\section{Problem and result}
We observe $n$ independent uniform random variables on $[0,1]$ in sequence. At each step we must decide immediately whether to accept the current observation. Acceptance ends the experiment. If we reach the last observation we must accept it. The loss is its rank in the entire sample, with rank one for the minimum. Write $v_n$ for the minimum expected loss over all rules with access to the full history, and put $v=\lim_n v_n$. The probability integral transform reduces the case of a known continuous distribution to this model. All logarithms are natural.
\begin{theorem}\label{thm:main}
There are constants $\ks>0$ and $D$, the latter a finite real number, such that
\begin{equation}\label{eq:main}
 v-v_n=\frac{2\ks\log n+D}{n}+o(n^{-1}).
\end{equation}
If $\tau_n,X_{\tau_n}$ denote the stopping index and the observation selected by the optimal rule, respectively, then
\[
 \ks=\lim_{a\downarrow0}\lim_{n\to\infty}
 \frac{\Pp(\tau_n>n-\lfloor an\rfloor)}{a^2},
 \qquad 2\ks=\lim_{n\to\infty} n\E X_{\tau_n}.
\]
Equation \eqref{eq:D} represents $D$ by absolutely convergent integrals and a series.
\end{theorem}
\noindent\textbf{Scope and attribution.}
Theorem 6 and Proposition 3 of sinana's preprint \cite{sinana}, posted on 13 December 2026, give the leading term and its relation to the selected height. We prove that the remainder after subtraction of the leading term has a limit and give a representation of it. Starting from the finite problem, we rederive the leading-order results we need. We do not evaluate $D$ or give a closed form for $v$. The representation of the constant still requires solving optimal stopping problems with prescribed histories. OpenAI Codex developed this argument using local research materials. It awaits independent review.

\subsection{Decomposing the error by two comparisons}
Group $2n$ independent uniforms into $n$ consecutive pairs. Denote the minimum and maximum of each pair by $m,M$, respectively. Consider two families of problems.
\begin{itemize}
\item In $\calC_\lambda$ we observe each pair simultaneously and, if we stop, select $m$. The loss is one plus the number of other pair minima below the selected value, plus $\lambda\in[0,1]$ times the number of other pair maxima below that value.
\item In $\calR_p$ every observation has unit weight. At the start of each pair an independent toss grants recall with probability $p$. With recall we see both observations together and may choose the smaller one. Otherwise we decide sequentially as usual. The same convention applies to the last pair. Future recall opportunities are unknown.
\end{itemize}
Write $C_n(\lambda),R_n(p)$ for the respective initial optimal values. Since $F(x)=\Pp(m\le x)=2x-x^2$, we have
\[
 C_n(0)=v_n,\qquad C_n(1)=R_n(1),\qquad R_n(0)=v_{2n}.
\]
Let $X$ be the original uniform observation ultimately selected in the game under consideration. Define
\begin{align}
 L_n(\lambda)&=n\E_{\calC_\lambda}\sum_{i=1}^n\ind_{\{M_i<X\}},\label{eq:L}\\
 K_n(p)&=n\sum_{k=1}^n\E_{\calR_p}[\ind_{\sur_k}\gap_k(H)]. \label{eq:K}
\end{align}
Here $k$ counts the remaining pairs including the current one, $\sur_k$ is the event that we have not stopped before the start of this pair, and $H$ records all past observations and their weights. Given the history, $\gap_k(H)$ is the increase in minimum expected loss when the current pair requires sequential decisions instead of allowing recall. Subsequent pairs still use coins with parameter $p$. Then
\begin{equation}\label{eq:interp}
 n(v_{2n}-v_n)=\int_0^1 L_n(\lambda)\dd\lambda+\int_0^1 K_n(p)\dd p .
\end{equation}

\noindent\textbf{Proof of \eqref{eq:interp}.}
For a fixed policy the first objective is affine in $\lambda$. The infimum is concave with slopes bounded in absolute value by $n$. At a differentiability point the slope of every optimal policy equals the derivative of the value. For the second family first use separate recall probabilities $p_i$. With the policy and the other coordinates fixed, the expectation is affine in $p_i$ with absolute slope at most $2n$. Thus the restriction of the value to the diagonal parametrized by $p$ is Lipschitz. At a given $p$ fix an optimal policy, including its decision functions for every sequence of coin outcomes. Its risk at other parameters is a polynomial tangent to the value at the given point wherever the diagonal value is differentiable. The diagonal derivative of the polynomial is the sum of its partial derivatives. Compare the two outcomes of coin $i$ with all other coins governed by their original laws. The losses agree on paths already stopped. On the other paths the conditional risk difference is precisely $-\gap_{n-i+1}(H)$. Here the optimal policy is obtained by backward induction at every history. Integration gives the identity. Accepting ties makes it possible to choose the backward decisions measurably in both parameters and histories.

\subsection{The main difficulty}
Both $L_n,K_n$ grow on the scale of $\log n$. Relative errors tending to zero in each range need not leave a convergent constant after summation. For each term we construct an approximation retaining the discrete terminal layer, with an integrable bound on the remainder. In $L_n$, inserting two small observations in a prescribed pair changes later optimal decisions. In $K_n$, the value of seeing the second observation includes its effect on the cost of continuation. Both effects enter the constant term.

\section{Uniform estimates for late optimal decisions}\label{sec:estimates}
Write $H(x)$ for the total weight of past observations strictly below $x$ and $\delta_y$ for unit mass at $y$. The mean count functions per pair in the two families are
\[
 g(x)=2x-(1-\lambda)x^2\quad(\calC_\lambda),\qquad
 g(x)=2x\quad(\calR_p).
\]
In both cases $x\le g(x)\le 2x$. Constants $C,c$ may change from line to line and are uniform in $n,k,\lambda,p$. In $\calC_\lambda$ we allow one entire pair to be replaced by two prescribed observations. The original rule is run on this input without advance knowledge of the replacement. The other pairs remain independent.

\subsection{A comparison problem with loss depending only on height}
Temporarily minimize $\E g(X)$ with the same decision opportunities. Denote the minimum with $k$ pairs left by $d_k$ and set $d_0=g(1)$ to encode compulsory selection in the last pair. Put
\[
 c_k=g^{-1}(d_{k-1}),\qquad Q(d)=d-d^2/4,\quad
 B(d)=d-d^2/2+d^3/12.
\]
In $\calC_\lambda$ we have
\[
 d_k=\E\min\{g(m),d_{k-1}\},\qquad \rho_k=(1-c_k)^2 .
\]
In $\calR_p$ write $b_k=Q(d_{k-1})/2$. If decisions are sequential, the first threshold is $b_k$ and the second is $c_k$. Hence
\begin{align*}
 d_k&=p B(d_{k-1})+(1-p)Q(Q(d_{k-1})),\\
 \rho_k&=p(1-c_k)^2+(1-p)(1-b_k)(1-c_k).
\end{align*}
Here $\rho_k$ is the probability of rejecting the entire pair, and $Q(d)=\E\min(2U,d)$ and $B(d)=\E\min(2m,d)$ for a uniform $U$. The saving in height cost from allowing recall in this pair is
\begin{equation}\label{eq:J}
 J_k=Q(Q(d_{k-1}))-B(d_{k-1})
 =d_{k-1}^3/24-d_{k-1}^4/64 \qquad(\calR_p).
\end{equation}

\begin{lemma}\label{lem:scalar}
Uniformly in both families,
\begin{align}
 d_k&=2/k+O(\log(\ee k)/k^2),&
 c_k&=1/k+O(\log(\ee k)/k^2),\label{eq:dk}\\
 \bB_k&:=\lim_{m\to\infty}m^2\prod_{j=k+1}^m \rho_j
 = k^2\{1+O(\log(\ee k)/k)\},& \bB_k&\asymp k^2 .\label{eq:Bk}
\end{align}
In particular $\bB_{k-1}=\rho_k\bB_k$ for $k\ge2$, and $\bB_k$ is always strictly positive. The symbol $\asymp$ means that the ratio is bounded above and below by positive constants independent of the parameters.
\end{lemma}
\begin{proof}
The selected observation is at least the minimum of $2k$ uniforms. Observing just the first entry of each pair and minimizing its expected selected value, switching to the smaller entry when recall is available, gives $d_k\le 4/(k+3)$. Indeed the minimum expectation with $r$ uniforms satisfies $a_1=1/2,\ a_{r+1}=a_r-a_r^2/2$, whence $1/a_{r+1}-1/a_r\ge1/2$. In the first family
$\Pp(g(m)\le z)=F(g^{-1}(z))=z+O(z^2)$ uniformly near zero. Integration, or the explicit recursion in the second family, gives
$d_k=d_{k-1}-d_{k-1}^2/2+O(d_{k-1}^3)$. Taking differences of reciprocals and summing gives \eqref{eq:dk}, with the same leading term for $b_k$ as for the other threshold. Thus
$\rho_k/(1-1/k)^2=1+O(\log(\ee k)/k^2)$. For $k\ge2$ we have $d_{k-1}<g(1)$, and every factor at a fixed index is continuous in the parameter and nonzero. Multiplication gives \eqref{eq:Bk}.
\end{proof}

\subsection{Empirical counts and comparison of value functions}
Set $j=n-k$. Just before a pair, let $Z=Z_{n,j}\ge1$ be the smallest parameter determined by the history for which the following bound holds (absorbing constants into $Z$).
\begin{equation}\label{eq:hist}
 |H(x)-jg(x)|\le Z\{1+(nx)^{2/3}\},\qquad 0\le x\le1 .
\end{equation}
We have $\Pp(Z>u)\le C\exp(-cu)$ even with the prescribed replacement. Indeed, at $x=l/n$ first omit the prescribed pair. The remaining independent summands are bounded by two and their total variance is at most $4l$. At deviation $u(1+l^{2/3})$ Bernstein's inequality gives $C\exp[-cu(1+l^{1/3})]$ for $u\ge1$. Sum over $l$ and interpolate using monotonicity and the Lipschitz constant two of $g$. Replacing one pair changes the count by at most two.

Let $V_r(H)$ denote the minimum expected rank with $r$ pairs left, the indicated history and future pairs from the family under study. Moving a past point to the right cannot increase the value. Adding one point of unit weight gives
\begin{equation}\label{eq:influence}
 0\le V_r(H+\delta_y)-V_r(H)\le \Pp(Y>y),
\end{equation}
where $Y$ is selected by the optimal rule without the extra point. Indeed we can reuse that rule in the augmented problem. For a smaller weight multiply the upper bound by that weight.

\begin{lemma}\label{lem:tube}
Write $a=k/n$ and let $P(Z)$ denote a nonnegative polynomial with constant coefficients that can be enlarged in successive inequalities. For $r=k-1\ge1$ augment $H$ by at most two points of weights at most one to obtain $H'$. Then
\begin{align}
 |V_r(H')-n d_r|&\le P(Z)(n/k)a^{1/3},&
 \E Y&\le P(Z)/k .\label{eq:comparison}
\end{align}
Here $\E Y$ refers to optimal continuation given $H'$. After rejecting the first entry in a sequential pair, one observation followed by $r$ pairs remains, and the corresponding height benchmark is $nQ(d_r)$. Within any pair the actual thresholds differ from the corresponding $c_k$ or $b_k$ by at most
\begin{equation}\label{eq:cut}
 P(Z)a^{1/3}/k .
\end{equation}
In the first family we fix the maximum $y$ and compare costs as functions of the minimum $x$. For defining the threshold the comparison extends to all of $[0,1]$, although only $x\le y$ is used. The compulsory threshold in the last pair is one.
\end{lemma}
\begin{proof}
For any selection $Y$ from $l$ fresh uniforms, its ordinary rank $L$ among them satisfies
\[
 l\E Y\le 2\E L+8,\qquad \E L\le2l\E Y+6 .
\]
For the first inequality integrate the binomial lower-tail bound $\ee^{-t/8}$ with mean $t$ on $\{lY>t,L\le t/2\}$. For the second use the upper-tail bound $\ee^{-t/6}$ with mean $t/2$ on $\{L>t,lY\le t/2\}$. In the first family the score from the new observations is between half the ordinary rank and the ordinary rank.

Under the height-optimal rule $u=n\E g(Y)=n d_r=O(n/k)$ and the expected score from fresh observations is $O(1)$. By \eqref{eq:hist} and Jensen's inequality the past contribution differs from $ju/n$ by at most $2+Z(1+u^{2/3})$. This proves the upper bound, also for the comparison after rejecting the first entry. Every competitor satisfies $u\ge n d_r=:u_0$. When $j\ge n/2$, use
$Z(u-u_0)^{2/3}\le (u-u_0)/2+C Z^3$ and $u_0 k/n=O(1)$ to bound the past contribution below by
$u_0-C(1+Z^3+Z u_0^{2/3})$. If $j<n/2$ then $u_0$ is bounded and nonnegativity suffices. For optimal continuation when $j\ge n/2$, retaining $u/4$ in the same lower bound gives $u\le P(Z)n/k$. When $j<n/2$ use the ordinary rank bound for the fresh sample. This proves \eqref{eq:comparison}. The same argument applies after rejecting the first entry in sequential play. For $k=1$ only one uniform remains and $Q(2)=1$, so direct integration suffices.

The conditional cost of immediate stopping is $1+H(x)+(k-1)g(x)$, with an additional $x$ for the sequential first entry or an observed count of zero or one for the sequential second entry. Its difference from $ng(x)$ is at most
$C[1+Z(1+(nx)^{2/3})]$. The continuation cost is nonincreasing in $x$ and the immediate cost is nondecreasing, giving a threshold. Where acceptance is optimal, absorbing $Z(nx)^{2/3}$ gives $nx\le P(Z)n/k$. In this range and below the height benchmark threshold, comparison of the costs bounds the error in the $g$ coordinate by $P(Z)a^{1/3}/k$. For $k\ge2$, $c_k$ is uniformly bounded away from one and $|g(x)-g(c_k)|\ge(1-c_k)|x-c_k|$. For the sequential first entry $g$ is linear. The remaining thresholds in the last pair are compulsory. This proves \eqref{eq:cut}.
\end{proof}

\subsection{Probability of reaching the terminal layer}
Put $P_k=\Pp(\sur_k)$. The following estimates require no lower bound on $P_k$. In the first family a superscript $+$ denotes probabilities under the prescribed input.
\begin{lemma}\label{lem:survival}
Uniformly in the parameters, also under the permitted replacement,
\begin{align}
 P_k&\le C(k/n)^2,\label{eq:surupper}\\
 \left|\frac{n^2P_k}{\bB_k}-\frac{n^2P_l}{\bB_l}\right|
 &\le C(l/n)^{1/4}\quad (1\le k\le l\le n),\label{eq:transport}
\end{align}
The second inequality assumes no prescribed replacement during the descent from $l$ pairs remaining to $k$. The probability of reaching any particular unprescribed pair and stopping there is at most $Ck/n^2$.
\end{lemma}
\begin{proof}
For an unprescribed pair, \eqref{eq:cut} bounds the difference between its conditional survival probability given the history and $\rho_k$ by $CP(Z)a^{1/3}/k$. The first family has density two on the triangle $x<y$. In the second we bound interval lengths successively for the two observations. To prove \eqref{eq:surupper} first truncate $Z$ at $C_0\lpa$ with $C_0$ sufficiently large. The exponential tail gives
\[
 |P_{k-1}-\rho_k P_k|
 \le C a^{1/4} P_k/k+C a^5/k \qquad (k\ge2).
\]
For $T_k=n^2P_k/\bB_k$, equation \eqref{eq:Bk} implies $T_{k-1}\le(1+Ca^{1/4}/k)T_k+Ca^3/k$. At the prescribed pair use $P_{k-1}\le P_k$ directly, introducing just one uniformly bounded factor. Since $T_n$ is bounded and for every $\eta>0$ we have $\sum_{k\le l}(k/n)^\eta/k\le C_\eta(l/n)^\eta$, the quantities $T_k$ are uniformly bounded. Substitution in the absolute difference bound gives \eqref{eq:transport}. We shall repeatedly use
\begin{equation}\label{eq:weighted}
 \E[\ind_{\sur_k}(1+Z)^s]\le C_s a^2\lpa^s\qquad (s>0).
\end{equation}
Split the expectation at the same truncation point. No independence is needed. Combining this estimate with the threshold bound $[C+P(Z)a^{1/3}]/k$ proves the last assertion.
\end{proof}

\section{The value of seeing the second observation in advance}\label{sec:recall}
We now consider $\calR_p$. Write $r=k-1$ and let the current pair in its original order be $x,y$. Set
\begin{align*}
 A(x)&=1+H(x)+2rx,\\
 A_1(x,y)&=A(x)+\ind_{\{y<x\}},\\
 A_2(x,y)&=\min\{A(y)+\ind_{\{x<y\}},V_r(H+\delta_x+\delta_y)\}.
\end{align*}
If $k=1$ omit continuation from $A_2$. Given $x$, deciding immediately compares the two mean costs, whereas waiting to see $y$ gives the mean of their minimum. Subtraction gives
\begin{equation}\label{eq:info}
 \gap_k(H)=\int_0^1 G(x)\dd x,\quad
 G(x)=\min\left\{\int_0^1(A_1-A_2)_+\dd y,\int_0^1(A_2-A_1)_+\dd y\right\}.
\end{equation}
Under recall, if we choose from the pair, its smaller entry is preferable since the larger one costs at least one more rank.

\begin{lemma}\label{lem:info}
For every history, uniformly in $p\in[0,1]$,
\begin{equation}\label{eq:infodiff}
 |\gap_k(H)-nJ_k|\le P(Z)\frac{n}{k^3}(k/n)^{1/6}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $k\ge2$. Write $D(x)=V_r(H+\delta_x)$ and $\Delta(y)=V_r(H+\delta_x+\delta_y)-D(x)$, suppressing the dependence of $\Delta$ on $x$. By \eqref{eq:influence} and \eqref{eq:comparison},
$0\le\Delta\le1$, $\int_0^1\Delta(y)\dd y\le P(Z)/k$.

If $A(x)\le D(x)$, the second observation beats both the first and continuation when $y<x$, while the first has lowest cost when $y>x$. Thus the first integral in \eqref{eq:info} is exactly
\[
 U(x)=\int_0^x(A(x)-A(y)+1)\dd y .
\]
If $A(x)>D(x)$, the second integral is at most $\int\Delta$ and vanishes when $A(x)\ge D(x)+1$. By the empirical estimate and \eqref{eq:comparison}, the support of $G$ lies in $x\le P(Z)/k$, where $U(x)\le P(Z)n/k^2$. Hence $\gap_k(H)\le P(Z)n/k^3$.

Put $a=k/n$ and $e=a^{1/3}$. Replacing the two costs in \eqref{eq:info} by $2nx$ and $\min(2ny,nd_r)$ gives the integral $nJ_k$. On the union of the supports of the two integrands, $A(x)$ differs from $2nx$ by at most $P(Z)ne/k$, and the same bound holds for the difference between $A_2(x,y)$ and $\min(2ny,nd_r)$. For $y\le P_1(Z)/k$ the latter follows directly from the empirical estimate. For larger $y$ choose the polynomial $P_1$ sufficiently large that both minima take the continuation term. Positive parts and minima preserve uniform error bounds. Integration yields
\begin{equation}\label{eq:one}
 |\gap_k(H)-nJ_k|\le P(Z)(n/k^3)\, k e .
\end{equation}
For $k=1$ this follows directly from the bound $|A(x)-2nx|\le P(Z)n^{2/3}$ on the entire interval and \eqref{eq:info}.

We next give a comparison without the factor $k$. Put $c=c_k=d_r/2$. On $[0,c]$ we have
$U(x)=nx^2+O(P(Z)ne/k^2)$. Whenever
\[
 x<c-P_2(Z)(e+1/k)/k
\]
holds, $D(x)-A(x)$ is at least $C_1(Z)n/k^2$, where $C_1$ can be any fixed positive polynomial by enlarging $P_2$. On $y\ge P_3(Z)/k$ we have $A(y)\ge D(x)$, and we can choose $P_3$ to ensure $y>x$. If $k\ge 2P_3(Z)$, the second integral is at least $(D(x)-A(x))/2\ge U(x)$. Thus $G=U$ in this range. For $x>c+P_2(Z)(e+1/k)/k$ we have $A(x)>D(x)+1$ and $G=0$. These comparisons are needed only on the union of the support above and $[0,c]$. The intervening interval has length at most $2P_2(Z)(e+1/k)/k$, and both $G$ and $nx^2\ind_{\{x\le c\}}$ are bounded by $P(Z)n/k^2$. If $k<2P_3(Z)$ the initial crude bound suffices after enlarging the polynomial. Hence
\[
 \left|\gap_k(H)-\frac{nc^3}3\right|
 \le P(Z)(n/k^3)(e+1/k).
\]
By \eqref{eq:J} we may replace $nc^3/3$ by $nJ_k$. Combining this with \eqref{eq:one} and separating the ranges $k\le e^{-1/2}$ and $k> e^{-1/2}$ gives \eqref{eq:infodiff}.
\end{proof}

\subsection{A uniform tail estimate}
In $\calC_\lambda$ prescribe pair $i$ to be $(u,v)$ with $0\le u\le v\le1$, and compare the selected value with $v$. For an ordinary sample the following formula holds without excluding any pair from the sum. Write $w=nv\ge1$, let $P_k^+$ denote the probability of reaching the pair, and put $k_i=n-i+1$.
\begin{lemma}\label{lem:tail}
Uniformly,
\begin{equation}\label{eq:tail}
 \Pp^{+}(X>v)=
 \sum_{\substack{k\le C_0/v\\k\ne k_i,\,1\le k\le n}}
 P_k^+[F(c_k)-F(v)]_+ +O(w^{-2-1/4}).
\end{equation}
Here $C_0$ is a sufficiently large fixed constant. In particular, the left side is at most $C/(1+nv)^2$. This upper bound also holds for $\calR_p$ without a prescribed replacement.
\end{lemma}
\begin{proof}
The prescribed pair cannot yield a selection strictly above $v$. For each other pair, use \eqref{eq:cut} and \eqref{eq:weighted} to compare the event of stopping in this pair above $v$ with its counterpart under the height threshold. The absolute error is at most $C a^{2+1/4}/k$, where $a=k/n$. Summation over $k\le C_0/v$ gives the stated error. In the second family the upper bound on the probability of stopping in each pair suffices over this range.

For the remaining pairs choose $C_0$ so the height threshold is at most $v/2$. If the actual threshold can exceed $v$ we must have $P(Z)a^{1/3}\ge kv/2$. Bound the indicator of this event by $[2P(Z)a^{1/3}/(kv)]^4$, multiply by the conditional stopping probability bound $C[1+P(Z)a^{1/3}]/k$ and use \eqref{eq:weighted}. Each term is at most $Ca^3/[k(kv)^4]$, so their sum is $O(w^{-3})$. The tail bound follows from \eqref{eq:surupper} and $F(c_k)\le C/k$.
\end{proof}

\subsection{A preliminary rate}
Averaging over the prescribed position and two independent uniforms, \eqref{eq:tail} gives
$L_n(\lambda)\le C n^2\int_0^1 v(1+nv)^{-2}\dd v=O(\log(\ee n))$.
Equations \eqref{eq:infodiff} and \eqref{eq:weighted} together with $J_k\le C/k^3$ likewise give $K_n(p)\le C\sum_{k=1}^n1/k$. By \eqref{eq:interp},
\begin{equation}\label{eq:rate}
 0\le v-v_n\le C\log(\ee n)/n .
\end{equation}
To see that a limit exists, multiply $n$ uniforms by an independent variable with distribution function $z^{n+1}$ and insert that variable as the maximum at an independent uniform position. This gives $n+1$ independent uniforms. Simulate the longer rule. If it selects the inserted maximum and real observations remain, take the next observation. If the insertion is last, stop no later than the last real observation. Rank cannot increase, so $v_n\le v_{n+1}$. The height rule and the ordinary rank bound in the proof of Lemma~\ref{lem:tube} give a uniform upper bound. Summing over $n,2n,4n,\ldots$ proves \eqref{eq:rate}.

\section{A common limit for both families and the terminal coefficient}\label{sec:common}
On $[0,1)\times[0,\infty)$ take a unit-intensity Poisson point process $\Pi$. Counts in disjoint regions of the plane are independent. The count in each bounded region is Poisson with mean equal to its area. Partition the time axis into $n$ equal cells and split each into two half-cells. Transform the minimum height $z$ in each half-cell by
\[
 \phi_n(z)=1-\exp(-z/(2n)),
\]
This gives two independent uniform random variables. For the minimum height $z$ of a whole cell, the transformation $1-\exp(-z/n)$ gives the uniform observation in the original problem with $n$ observations. We use the same point process for different grids, with additional independent randomness for the recall coins. At this stage the point process serves only to couple different samples.

\subsection{The first disagreement}
Consider a rule for $n$ observations that may use independent randomness and incurs an excess cost of $\epsilon$ above the optimum. The probability that it selects a different index from the optimal rule is at most $C\sqrt{\epsilon}$. Indeed, at the first disagreement the conditional risk difference is at least the absolute gap between the costs of immediate stopping and optimal continuation. Hence the probability that this disagreement occurs at a gap exceeding $\eta$ is at most $\epsilon/\eta$. We can bound the small-gap events along the positions reached by the optimal rule. With $k\ge2$ observations remaining, the immediate cost grows with slope at least $k-1$ and the continuation cost is nonincreasing. The interval on which the absolute gap is at most $\eta$ therefore has length at most $2\eta/(k-1)$. By \eqref{eq:surupper} for $\calC_0$, the total probability of these events is bounded by
$C\eta\sum_{k=2}^n(k/n)^2/(k-1)\le C'\eta$. Disagreement at the last observation is impossible. Take $\eta=\sqrt{\epsilon}$. The comparison of costs here is made only at the stopping time of the first disagreement, after which no continuation can improve on the optimal one.

Consider a finer grid of $N$ cells, where $N$ is a multiple of $n$. Upon observing the minimum of each coarse cell at its start, one can sample the fine data in that cell from their conditional law and simulate the fine rule. If it selects within the cell, select the coarse cell minimum. This simulation uses only the current and previous cells. The resulting rank is no greater than the rank under the fine rule on each path. Similarly, for any rule in either family, one can simulate the two half-cell minima and the independent coin given the whole-cell minimum, then select the minimum of the cell where the rule stops. Its rank in the coarse sample is no greater than the original loss. Both simulations use only conditional sampling, without access to later coarse cells.

By \eqref{eq:rate}, when we project optimal rules in this way, the probability of selecting a different coarse cell from the optimal $n$-cell rule is uniformly bounded by
\begin{equation}\label{eq:agree}
 \epsilon_n=C\sqrt{\log(\ee n)/n}.
\end{equation}
This also applies to the stopping cells of $\calC_\lambda,\calR_p$, since the corresponding optimal values lie in the interval with endpoints $v_n,v_{2n}$.

\begin{lemma}\label{lem:atom}
The point process $\Pi$ admits a random point $(T,Y)$ defined almost surely. The probability that the minimum point in the cell selected by the original $n$-cell optimal rule equals $(T,Y)$ tends to one. For either family, every fixed parameter and every $k$,
\[
 |P_k-s(k/n)|\le\epsilon_n,\qquad
 s(a)=\Pp(T>1-a).
\]
Here there is no prescribed replacement, and the bound is uniform in the parameter. Also, $nX_{\tau_n}\to Y$ in probability and in mean.
\end{lemma}
\begin{proof}
Suppose the points selected on two nested grids both lie below $n^{1/4}$ and no coarse cell contains two points below this height. Selecting the same coarse cell then means selecting the very same point. The probability of a double occurrence in any coarse cell is at most $n(n^{1/4}/n)^2/2$. Applying Lemma~\ref{lem:tail} to $\calC_0$ and noting that the original uniform variable is $F(m)$, we find that on either grid the probability of selecting a point above $n^{1/4}$ is $O(n^{-1/2})$. We can compare any two grids through a common multiple. Thus the selected points are Cauchy in probability for the discrete metric that distinguishes any two different points. Take a subsequence for which the probabilities of disagreement between successive terms are summable. It is eventually constant almost surely, and returning to the full sequence gives $(T,Y)$. Almost surely there is no point at any given deterministic time, so $T$ is atomless. Letting the common multiple tend to infinity and applying \eqref{eq:agree} gives the stated survival comparison, possibly with a larger constant. Finally, $n(1-\exp(-Y/n))\to Y$, and the tail bound implies uniform integrability of $nX_{\tau_n}$.
\end{proof}

\subsection{The common point and the optimal rule}
The common point $(T,Y)$ can indeed be selected online in the strip. For each fixed $t$ consider only cells completed by $t$. From these cells we know whether the coarse rule has selected and, if so, the height selected. By convergence to the common point and $\Pp(T=t)=0$, the indicator and corresponding height converge in probability to the indicator of $\{T\le t\}$ and to $Y$ on this event. Using the completed natural filtration at rational times and then right continuity, we see that $T$ is a stopping time and the selected height is measurable at that time. On paths where the common point is the minimum of the chosen cell, the two ranks agree as soon as the finitely many points below $Y$ and the common point all occupy separate cells. This separation eventually holds almost surely. Applying Fatou's lemma along a subsequence bounds the expected rank of the common point on the strip by $v$. Conversely, any strip rule can be projected onto $n$ cells by conditionally filling in each cell given its minimum, so its expected rank is at least $v_n$. Passing to the limit shows that the common point is optimal on the strip.

\subsection{From a fixed fraction to the last few pairs}
For $0<a<b\le1$, letting $k/n\to a,l/n\to b$ in \eqref{eq:transport} yields
\[
 |s(a)/a^2-s(b)/b^2|\le C b^{1/4}.
\]
Hence the finite limit $\ks=\lim_{a\downarrow0}s(a)/a^2$ exists, and $s(a)=\ks a^2+O(a^{2+1/4})$. We also need a uniform finite-sample error bound. Set $l=\max(k,\lceil n^{7/8}\rceil)$. First apply \eqref{eq:transport} to move to $l$, then use Lemma~\ref{lem:atom} and \eqref{eq:Bk}. Since
$\epsilon_n(n/l)^2=O(n^{-1/4}\sqrt{\log(\ee n)})$, we may take $\beta=1/40$ and obtain
\begin{equation}\label{eq:normal}
 \left|\frac{n^2P_k}{\bB_k}-\ks\right|
 \le C\{(k/n)^{1/4}+n^{-\beta}\}.
\end{equation}
It is important here to retain $\bB_k$ in its original form. Replacing it by $k^2$ would change the contribution of fixed $k$ to the constant term.

\subsection{Identification and positivity of the coefficient}
Return to the original problem with $n$ observations. Make a cut with $k=\lfloor an\rfloor$ observations left, keep all earlier optimal decisions unchanged and replace only the last $k$ observations by $l=\lfloor ba n\rfloor$ observations, for fixed $b>0$. Paths on which selection occurs before the cut contribute the unconditional amount $(l-k)\E[X_{\tau_n}\ind_{\sur_k^c}]$ to the change in expected rank. On histories still active at the cut, finish with the rule minimizing the expected selected value. Write $a_r$ for the uniform recursion in the proof of Lemma~\ref{lem:scalar}. By the argument of \eqref{eq:comparison}, the conditional expected costs of the original optimal continuation and the new finishing rule are respectively
\[
 n a_k+O_b(P(Z)a^{-2/3}),\qquad n a_l+O_b(P(Z)a^{-2/3}).
\]
Here $H$ is the ordinary count for $n-k$ uniform observations and we take $g(x)=x$ in \eqref{eq:hist}. Both bounds for the original problem follow as in the proof of Lemma~\ref{lem:tube}. For the new rule, the expected selected value is known and the expected rank among new observations is bounded. Thus the empirical count bound gives both inequalities. The term $na_l-(n-k)a_l=O_b(1)$ can be absorbed. Compare $v_{n-k+l}$ with $v_n$, apply \eqref{eq:weighted} and first let $n\to\infty$. Since $r a_r\to2$, this gives
\[
 0\le (b-1)a\,\E[Y\ind_{\{T\le1-a\}}]
 +2s(a)(b^{-1}-1)/a+O_b(a^{4/3}\lpa^{C}).
\]
Dividing by $a$ and letting $a\downarrow0$ gives $(b-1)\E Y+2\ks(b^{-1}-1)\ge0$ for every $b>0$. The minimum at $b=1$ implies $\E Y=2\ks$. Since $n\E X_{\tau_n}\ge n a_n\to2$, we have $\ks\ge1$.

\section{Survival after prescribing a pair of small observations}\label{sec:extra}
In $\calC_\lambda$ write
\begin{equation}\label{eq:average}
 A_{n,\lambda}(v)=\frac1n\sum_{i=1}^n\int_0^1
 \Pp^{i,qv,v}(X>v)\dd q,\qquad
 \Psi_\lambda(v)=\sum_{k\ge1}\bB_k[F(c_k)-F(v)]_+ .
\end{equation}
The superscript indicates that pair $i$ is forced to equal $(qv,v)$, with all other inputs unchanged. For each $v>0$ the sum defining $\Psi_\lambda$ has only finitely many nonzero terms. The joint density is 2, so
\begin{equation}\label{eq:Lrep}
 L_n(\lambda)=2n^2\int_0^1 v A_{n,\lambda}(v)\dd v.
\end{equation}

\begin{lemma}\label{lem:insertion}
There exists an absolute constant $\gamma>0$ such that for $1\le w=nv\le n$,
\begin{equation}\label{eq:insert}
 |w^2 A_{n,\lambda}(v)-\ks v^2\Psi_\lambda(v)|\le C w^{-\gamma}.
\end{equation}
\end{lemma}
\begin{proof}
It suffices to consider large $w$. Set $b=w^{-1/32}$, $l=\lceil bn\rceil$ and $u_0=\sqrt w/n$. Discard positions and ratios with $i>n-l$ or $q<w^{-1/2}$. Their total proportion is at most $C b$. By \eqref{eq:tail} their contribution to the left side is at most $C b$, and the reference term is bounded as well since $\Psi_\lambda(v)\le C/v^2$.

For the retained inputs, couple the original and modified paths by using the same other pairs. First compare the events of reaching the last $l$ pairs. The original pair minimum at position $i$ is below $u_0$ with probability at most $2u_0$. With at least $l$ pairs remaining, \eqref{eq:cut} bounds the probability that any threshold exceeds $u_0$ by $C/(b\sqrt w)$, where the probability is taken over the history at an individual step. Thus the probability that either path selects at the replacement position is at most $C/(bn)+C/(b\sqrt w)$. The first term handles the original input and the second the prescribed input, whose pair minimum is at least $u_0$.

Thereafter, until $l$ pairs remain, suppose both paths are still active and both entries of the original pair at the prescribed position also exceed $u_0$. The histories differ only in the two entries at that position, all at least $u_0$. With $k\ge l+1$ pairs currently remaining, remove those entries to obtain the common history $H_0$. Its empirical parameter is at most the original one plus a constant. Fix the current pair $x\le y$. Using \eqref{eq:influence} and \eqref{eq:comparison} to compare each history after rejection with the common history bounds the difference of the two continuation costs by
\[
 C P(Z)/(k u_0).
\]
The immediate costs coincide for $x<u_0$. For heights up to $u_0\le1/2$, the immediate cost grows in $x$ with slope at least $k-1$ and the continuation cost is nonincreasing. Thus for fixed $y$ the interval in $x<u_0$ where the decisions disagree has length at most $C P(Z)/(k^2 u_0)$. Integrate against the density on the triangle and average over the past. This requires no separation of the history from the survival event.

We must also control acceptance of $x\ge u_0$ in a new ordinary pair. For each history the conditional probability of this event is at most $2h\ind_{\{h\ge u_0\}}$, where $h=[C+P(Z)a^{1/3}]/k$ bounds the thresholds simultaneously for every $y$. Using $h\ind_{\{h\ge u_0\}}\le h^2/u_0$ bounds the expectation by $C/(k^2u_0)$. Summing the disagreement probabilities gives
\[
 |P_l^+-P_l|\le C\{u_0+1/(bn)+1/(b\sqrt w)\}.
\]
Multiply this estimate by $n^2/\bB_l\le C/b^2$. Since $w\le n$, the resulting bound still decays as a negative power of $w$. Now apply \eqref{eq:transport} and \eqref{eq:normal}. The prescribed position precedes all these terminal intervals, so
\[
 \sup_{k\le l}\left|n^2P_k^+/\bB_k-\ks\right|
 \le C\left\{ b^{1/4}+n^{-\beta}+b^{-3}w^{-1/2}\right\}.
\]
For sufficiently large $w$ we have $C_0/v<l$, and hence the entire summation range in \eqref{eq:tail} lies in this interval. Substituting the estimate, using $\Psi_\lambda(v)\le C/v^2$ and restoring the discarded part proves \eqref{eq:insert}. For example, one may take $\gamma=1/160$.
\end{proof}

\begin{lemma}\label{lem:Psi}
As $v\downarrow0$, uniformly in $\lambda$,
\begin{equation}\label{eq:Psi}
 v^2\Psi_\lambda(v)=\frac13+O(v\log(\ee/v)).
\end{equation}
\end{lemma}
\begin{proof}
We need only compare terms with $k\le C_0/v$. By \eqref{eq:dk}, \eqref{eq:Bk} and the Lipschitz property of the positive part,
\[
 \left|\bB_k[F(c_k)-F(v)]_+-2(k-vk^2)_+\right|
 \le C\{\log(\ee k)+k^2v^2\}.
\]
The leading term of the sum is $\int_0^{1/v}2(x-vx^2)\dd x=1/(3v^2)$. A bound on the derivative over the interval gives a difference of $O(1/v)$ between the sum and the integral. Summing the remaining terms proves the result.
\end{proof}

\section{Two limits away from the horizon}\label{sec:interior}
This section requires only limits at fixed remaining times. The uniform estimates of the previous two sections will extend the analysis to both endpoints. This avoids a continuity assumption on the dependence of the optimal policy on the entire history.

\subsection{A common value function conditional on the past}
For $a>0$ and a nonnegative locally finite historical count $H$, assume $H(z)\le K(1+z)$. Let $U_m(a,H)$ be the minimum expected loss for $m$ independent exponential observations of rate $a/m$ seen sequentially, with loss equal to rank among the new observations plus $H(\text{selected height})$. Define
\begin{equation}\label{eq:U}
 \calU(a,H)=\sup_{m\ge1} U_m(a,H).
\end{equation}
The supremum is finite. Indeed, transform the exponential observations to uniforms and, with $k$ observations remaining, use the threshold $\min(1,2/k)$. For $m\ge2$ the probability of reaching the stage with $k\ge2$ observations left is $k(k-1)/(m(m-1))$, and the probability of stopping at that stage is $2(k-1)/(m(m-1))$. The conditional mean of the uniform variable at selection there is $1/k$. After transformation back to exponential height, the conditional mean is at most $C m/(ak)$ (use the exponential mean directly when $k=2$). Summation yields $\E Y\le C/a$ and a bounded expected ordinary rank. The case $m=1$ is immediate.

Fix $0<t<1$ and put $a=1-t,\ i=\lfloor nt\rfloor$ and $r=n-i$. Just before pair $i$ we have observed $i-1$ pairs. After rejecting pair $i$, consider the continuation problem with $r$ pairs left. Using the common process of Section~\ref{sec:common}, let $H_t$ count the heights in $[0,t)$ with unit weight. Almost surely $H_t(z)\le K(1+z)$, where $K$ can be taken to be a random variable with moments of every order, by summing Poisson exponential tail bounds over integer heights. Record the history in height coordinates, where the height corresponding to a raw observation $x$ is
$\psi_n(x)=-2n\log(1-x)$.

\begin{lemma}\label{lem:macro}
In either family, augment the observed history above by finitely many points in height coordinates, with their positions converging from at or above their limits and their weights fixed. The corresponding continuation value converges to
$\calU(a,H_t+\text{limiting added points})$. Fixed weights may also be zero. For each fixed $t$ this holds almost surely when the original history comes from the point process above.
\end{lemma}
\begin{proof}
Write $H$ for the limiting history and $H_n$ for the finite history. We have $H_n\le H$, since past half-cell minima are points of $\Pi$ with weight at most one and $(i-1)/n\le t$. On every bounded height range, almost surely all points eventually occupy distinct whole cells and none is at time $t$. Thus $H_n(z_n)\to H(z)$ whenever $z_n\to z$ and $z$ is not a point of the history. We chose $i=\lfloor nt\rfloor$ to ensure that the remaining time satisfies $a_n=r/n\ge a$. For fixed $0<t<1$ we consider only sufficiently large $n$, so $1\le i<n$.

A lower bound allows within-pair recall and counts only the pair minimum. An upper bound requires fully sequential decisions and counts each observation. Both retain the same history $H_n$. The upper bound is $U_{2r}(a_n,H_n)\le U_{2r}(a,H)\le\calU(a,H)$ by rescaling the same exponential variables. In the lower problem, divide the $r$ cells into a fixed number $m$ of consecutive groups, as evenly as possible, each of length $\lfloor r/m\rfloor$ or $\lceil r/m\rceil$. Allowing recall throughout each group and counting only the group minimum gives another lower bound. The independent group minima have rates equal to their group lengths divided by $n$, tending to $a/m$. The value of this problem with fixed $m$ converges to $U_m(a,H)$. To see this, couple the inputs by dividing the same unit-rate exponential variables by the respective rates. For every candidate index the realized rank and the historical count converge almost surely, since the limiting inputs have no ties and avoid the points of the history. The maximum absolute cost difference over all indices has an integrable bound. Both sets of decision functions can be expressed on the common unit-rate exponential inputs, so the difference in optimal risks tends to zero as well. Taking the supremum over $m$ completes the proof.
\end{proof}

\subsection{Exceedance probability after prescribing a pair}
Let $w>0,\ q\in(0,1)$. At time $t$ insert the raw pair $(qw/n,w/n)$. The two heights converge from above to $z=2qw,\ h=2w$. Put
\begin{align*}
 S_t(z)&=1+H_t(z)+(1-t)z,\\
 D_{t,z,h}(\xi)&=\calU(1-t,H_t+\delta_z+\xi\delta_h).
\end{align*}
$D_{t,z,h}$ is concave and 1-Lipschitz in $\xi\in[0,1]$. Indeed, each $U_m$ is concave, and the grouping argument of Lemma~\ref{lem:macro} shows that $U_m$ converges as $m\to\infty$ to $\calU$. Alternatively, apply Lemma~\ref{lem:macro} directly to take a pointwise limit of finite continuation values. Concavity would not follow from an arbitrary supremum of concave functions.

Define
\begin{multline}\label{eq:Amacro}
 A_\lambda(w)=\int_0^1\!\int_0^1
 \E\left[\ind_{\{T<t,\,Y>2w\}}\right.\\
 \left.{}+\ind_{\{T>t\}}\ind_{\{S_t(2qw)>D_{t,2qw,2w}(\lambda)\}}
 D_{t,2qw,2w}'(\lambda)\right]\dd q\dd t .
\end{multline}
Where the derivative fails to exist, we may assign any value in $[0,1]$. The arguments below require the integral only for almost every parameter value.
\begin{lemma}\label{lem:Amacro}
For almost every $(\lambda,w)$,
$A_{n,\lambda}(w/n)\to A_\lambda(w)$.
\end{lemma}
\begin{proof}
For fixed $t$, the prescribed input cannot affect whether the rule has stopped before pair $i$. By \eqref{eq:agree} and Lemma~\ref{lem:atom}, the indicator of stopping earlier with selected height above $\psi_n(w/n)$ converges in probability to $\ind_{\{T<t,Y>2w\}}$. Indeed, the selected pair minimum is the minimum in the whole cell, and $Y$ has no atom at a fixed height.

If the rule reaches the pair, the conditional cost of immediate acceptance converges to $S_t(z)$ and the cost of rejection converges by Lemma~\ref{lem:macro} to $D_{t,z,h}(\lambda)$. For fixed $\lambda,h$ and past history, the former is strictly increasing in $z$ and the latter is nonincreasing. Equality can therefore occur for at most one $q$. Acceptance cannot result in a value strictly above $w/n$. Upon rejection, the conditional probability that a future selection exceeds $w/n$ is exactly a supporting slope from above of the finite continuation value as a function of the added second point's weight $\xi$ at $\xi=\lambda$. We vary the weight of this \emph{single} point, keeping the scoring parameter $\lambda$ in all other pairs. Indeed, the risk of any fixed optimal continuation is affine in $\xi$. By Lemma~\ref{lem:macro}, for every $\xi$ the limit is $D_{t,z,h}(\xi)$. At points of differentiability, bounding the slopes by difference quotients from both sides gives convergence to $D'_{t,z,h}(\lambda)$. The limiting function is independent of the parameter $\lambda$ used in the future, so we may fix $t,q,w$ and the past before excluding a null set of $\xi$. All quantities being integrated are bounded. Apply Fubini's theorem and bounded convergence. Integrating with $i=\lfloor nt\rfloor$ misses $i=n$. Setting the integrand to zero for $i=0$ gives an error of at most $1/n$.
\end{proof}

\subsection{Value of within-pair recall at an ordinary position}
For $t\in(0,1)$ use the same history to define
\[
 D_t(z)=\calU(1-t,H_t+\delta_z),\qquad
 D_t(z,w)=\calU(1-t,H_t+\delta_z+\delta_w).
\]
Let
\begin{equation}\label{eq:gm}
 G_t(z)=
 \begin{cases}
 \displaystyle\int_0^z \{S_t(z)-S_t(w)+1\}\dd w,& S_t(z)<D_t(z),\\[4pt]
 \displaystyle\int_z^\infty [\min\{S_t(w)+1,D_t(z,w)\}-S_t(z)]_+\dd w,& S_t(z)>D_t(z),\\[4pt]
 0,&S_t(z)=D_t(z).
 \end{cases}
\end{equation}
The second line accounts for changes in the continuation cost after observing another small value. Put
\[
 I(t)=\frac14\,\E\left[\ind_{\{T>t\}}\int_0^\infty G_t(z)\dd z\right].
\]
\begin{lemma}\label{lem:Imacro}
If $i=\lfloor nt\rfloor,k=n-i+1$, then
$n^2\E_{\calR_p}[\ind_{\sur_k}\gap_k(H)]\to I(t)$, independently of $p$.
\end{lemma}
\begin{proof}
In \eqref{eq:info} set $x=\phi_n(z),y=\phi_n(w)$. Then $A(x)\to S_t(z)$, $D(x)\to D_t(z)$, and the continuation value including $x,y$ converges to $D_t(z,w)$ for almost all $z,w$. Again the two limiting costs can coincide for at most one $z$.

To control the integration range, first fix $t$ and the point process above. The trial policy introduced before Lemma~\ref{lem:macro} gives $D(x)\le C_t(1+K)$ for every $x$. By the comparison between rank in the new sample and the mean selected value, the optimal continuation without the second added point satisfies $\E Y_{\rm raw}\le C_t(1+K)/n$. Since $A(x)\ge2rx$, $G(x)$ can be nonzero only for $x\le C_t(1+K)/n$. On this range $A(x)$ is bounded pathwise for all sufficiently large $n$, because $\psi_n(x)\le4nx$ when $x\le1/2$. When $A(x)\le D(x)$, use $G\le U(x)$. Otherwise use $G\le\int\Delta$. Thus after the change to height coordinates, on each such path both $nG(\phi_n(z))$ and its support are eventually bounded.

If $S_t(z)<D_t(z)$, then eventually $A(x)<D(x)$ with the gap bounded away from zero. For $y\in[1/2,1]$, $A(y)$ eventually exceeds $D(x)$, so the second integral in \eqref{eq:info} is bounded away from zero while the first integral $U(x)$ is $O(1/n)$. After multiplication by $2n$ the limit is the first line of \eqref{eq:gm}. If $S_t(z)>D_t(z)$, the first integral is bounded away from zero because $\int\Delta=O(1/n)$. Only $y>x$ can contribute to the second integral, and we must have
$\Delta(y)\ge A(x)-D(x)$. By \eqref{eq:influence} and Markov's inequality, $\Delta(y)\le C_t(1+K)/(ny)$, so for fixed $z$ the contributing values of $w$ are eventually bounded. Multiplication by $2n$ gives the second line.

Change variables once more in the integral. Since $\phi_n'(z)=\exp(-z/(2n))/(2n)$, we obtain $n^2\gap_k(H)\to\frac14\int G_t$ almost surely. By Lemma~\ref{lem:info} and the uniform moment bounds on $Z$, these variables have bounded second moments for fixed $t$. The indicators converge in probability by \eqref{eq:agree}, so we may take expectations.
\end{proof}

\section{Subtracting the divergent terms and summing}\label{sec:sum}
\subsection{Constant term for the additional rank cost}
Put
\[
 f_{n,\lambda}(w)=2w^2 A_{n,\lambda}(w/n),\qquad
 f_\lambda(w)=2w^2 A_\lambda(w),\qquad
 b_\lambda(v)=2\ks v^2\Psi_\lambda(v).
\]
Then \eqref{eq:Lrep} equals $\int_0^n f_{n,\lambda}(w)\dd w/w$. By Lemma~\ref{lem:insertion},
$|f_{n,\lambda}(w)-b_\lambda(w/n)|\le Cw^{-\gamma}$ for $1\le w\le n$. By Lemma~\ref{lem:Psi},
$b_\lambda(v)=2\ks/3+O(v\log(\ee/v))$. On $0<w<1$ use $f_{n,\lambda}\le 2w^2$. Thus on the interval $[1,n]$ we add and subtract $b_\lambda(w/n)$, change variables to $v=w/n$, and apply Lemma~\ref{lem:Amacro} and dominated convergence to obtain
\begin{align}
 \int_0^1 L_n(\lambda)\dd\lambda
 &=\frac{2\ks}3\log n+D_C+o(1),\label{eq:LC}\\
 D_C&=\int_0^1\left\{
 \int_0^\infty\left[f_\lambda(w)-\frac{2\ks}3\ind_{\{w\ge1\}}\right]\frac{\dd w}{w}
 +\int_0^1\left[b_\lambda(v)-\frac{2\ks}3\right]\frac{\dd v}{v}
 \right\}\dd\lambda .\label{eq:DC}
\end{align}
In the first term $w$ is fixed and $v$ tends to zero. In the second $v$ is fixed and $w$ increases with $n$. Both limiting regimes contribute to the constant. All integrals after subtraction converge absolutely.

\subsection{Constant term for within-pair recall}
In this subsection write $\bB_k(p)$ and $J_k(p)$ to make the dependence explicit. Lemma~\ref{lem:info}, \eqref{eq:weighted} and \eqref{eq:normal} give
\begin{equation}\label{eq:remainder}
 \left|n\E[\ind_{\sur_k}\gap_k(H)]-\ks\bB_k(p)J_k(p)\right|
 \le \frac Ck\left\{(k/n)^{1/8}+n^{-\beta}\right\}.
\end{equation}
Here we absorb fixed powers of $\lpa$ into $(k/n)^{-1/24}$. Also,
\[
 \bB_k(p)J_k(p)=\frac1{3k}+O(\log(\ee k)/k^2).
\]
Sum the signed difference inside the absolute value on the left of \eqref{eq:remainder}. Multiply the difference for pair $i=n-k+1$ by $n$ and assign it to the interval $[i/n,(i+1)/n)$. Temporarily omit the term with $i=n$, whose difference is $o(1)$. Set the function to zero on $[0,1/n)$. Since $n^{-\beta}\le(k/n)^\beta$, this step function is bounded in absolute value by $C(1-t)^{-1+\beta}$. Lemma~\ref{lem:Imacro} gives the pointwise limit. Integrating over $t,p$ and writing $\gamma_E=\lim_{n\to\infty}(\sum_{k=1}^n1/k-\log n)$ gives
\begin{align}
 \int_0^1 K_n(p)\dd p
 &=\frac{\ks}3\log n+D_R+o(1),\label{eq:KR}\\
 D_R&=\frac{\ks\gamma_E}3+
 \ks\int_0^1\sum_{k=1}^\infty
 \left[\bB_k(p)J_k(p)-\frac1{3k}\right]\dd p \notag\\
 &\hspace{1em}+\int_0^1\left[I(t)-\frac{\ks}{3(1-t)}\right]\dd t .\label{eq:DR}
\end{align}
The series and integrals after subtraction again converge absolutely. The series with $1/(3k)$ subtracted retains the effect of compulsory selection in the last few pairs.

\subsection{Recovering the original problem from adjacent pairs}
From \eqref{eq:interp}, \eqref{eq:LC} and \eqref{eq:KR},
\[
 n(v_{2n}-v_n)=\ks\log n+D_C+D_R+o(1).
\]
Substitute $2^jn$ in succession and telescope over $j\ge0$. Denoting the remainder above by $e_n$, we have $\sum_{j\ge0}2^{-j}|e_{2^jn}|\le2\sup_{m\ge n}|e_m|\to0$. Since
$\sum_{j\ge0}2^{-j}=\sum_{j\ge0}j2^{-j}=2$, we obtain \eqref{eq:main} with
\begin{equation}\label{eq:D}
 \boxed{\ D=2D_C+2D_R+2\ks\log 2\ } .
\end{equation}
This proves Theorem~\ref{thm:main}.\hfill$\square$

\begin{corollary}\label{cor:accel}
The following relation between the optimal values at three sample sizes requires no prior knowledge of $\ks,D$.
\[
 4v_{4n}-4v_{2n}+v_n=v+o(1/n).
\]
\end{corollary}
\noindent This follows by substituting the expansion at each sample size. The combination cancels the first two correction terms. The unknown remainder has no explicit bound on its constant or sign, so this approximation gives no deterministic finite-sample bound.

\subsection{Relation to the literature and scope of the checks}
For the finite-sample optimal stopping problem see \cite{bf}. The Poisson strip and the use of cell minima appear in \cite{gnedin}. We draw on comparisons of empirical counts in the terminal layer from an earlier unpublished manuscript of this project and prove the required estimates here. The earlier preprint \cite{sinana} decomposed the leading term into two losses. Its Theorem~6 implies $n(v-v_n)/\log n\to2\ks$. We rederive the leading term to establish the uniform bounds required for the finer expansion and make no claim of novelty for that term. The main steps to check here are \eqref{eq:infodiff}, \eqref{eq:insert}, Lemma~\ref{lem:macro} and \eqref{eq:remainder}. Finite computations can check selected identities and scales but cannot establish these limits.

\clearpage

\begin{thebibliography}{9}
\bibitem{bf} F.\,T. Bruss and T.\,S. Ferguson (1993). Minimizing the expected rank with full information. \emph{Journal of Applied Probability} 30, 616--626. \href{https://doi.org/10.1017/S0021900200044351}{DOI}.
\bibitem{gnedin} A.\,V. Gnedin (2007). Optimal stopping with rank-dependent loss. \emph{Journal of Applied Probability} 44, 996--1011. \href{https://arxiv.org/abs/0705.2976}{arXiv:0705.2976}.
\bibitem{sinana} sinana (2026). Robbins' problem: thresholds, an integral formula and the finite-sample correction. Zenodo, 13 December. \href{https://doi.org/10.5281/zenodo.25155006}{doi:10.5281/zenodo.25155006}.
\end{thebibliography}
\end{document}